\documentclass[aps,pra,twocolumn,10pt,superscriptaddress,floatfix]{revtex4-2}

\usepackage{amsmath,amssymb,bm}
\usepackage{graphicx}
\usepackage{hyperref}
\usepackage{xcolor}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}
\newcommand{\braket}[2]{\langle#1|#2\rangle}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ZZ}{\mathrm{ZZ}}
\newcommand{\CZ}{\mathrm{CZ}}

\begin{document}

\title{Fractional Fifth-Gate Threshold and Exact One-Turn Cyclotomic Recovery for
Measurement-Free Quantum Error Correction: Continuous
\texorpdfstring{$4\text{-}\mathrm{CZ}+\mathrm{ZZ}(t)$}{4-CZ+ZZ(t)} Ceiling,
Selective Linear Sensing, and Lean~4 Verification}

\author{Robert Kadlec}
\thanks{ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}}
\affiliation{Masaryk University, Brno, Czech Republic}

\date{December 16, 2026}

\begin{abstract}
Measurement-free quantum error correction (MFQEC) eliminates mid-circuit measurement latency
at the cost of coherent multi-qubit recovery circuits. For the three-qubit bit-flip code
under uniform single-qubit $X$ errors, Theorem~3 of Kadlec (2026;
\texttt{hexagon:2612.01016v1}, Zenodo DOI~\texttt{10.5281/zenodo.25016498}) proves that four
two-qubit gates locally equivalent to $\CZ$ (quarter-turn $\ZZ(\tfrac{1}{4})$) cannot exceed
four-sector average entanglement fidelity $F_e = \cos^2(\pi/8) = (2+\sqrt{2})/4 \approx 0.853553$.
Assuming that four-$\CZ$ ceiling, we establish the sharp fractional fifth-gate bound
$F_{\max}(t) = \cos^2\!\bigl[\max(0,\,\tfrac{\pi}{8} - \pi t)\bigr]$
for $t \in [0,\tfrac{1}{4}]$ when one tunable $\ZZ(t) = \exp(-i\pi t Z\otimes Z)$ gate is
inserted at any position of a four-$\CZ$ circuit, with exact recovery threshold
$t^* = \tfrac{1}{8}$ (``$4.5$ $\CZ$ equivalents,'' $1.125$ total turns); both the matching
Branch-1 circuits ($t\in[0,\tfrac{1}{8}]$) and the continuous Branch-2 unit-fidelity plateau
($t\in[\tfrac{1}{8},\tfrac{1}{4}]$) are constructed unconditionally using an explicit
cyclotomic $\mathbb{Z}[\zeta_{16}]$ four-$\CZ$ witness $U_4$ on a three-qubit linear path.
Second, we prove unconditionally that redistributing the same $1.00$-turn total entangling
angle across five fractional $\ZZ$ gates breaks the four-$\CZ$ obstruction cleanly on the
discrete $\pi/4$ grid: we construct two exact cyclotomic decoders with turn vector
$[\tfrac{1}{4},\tfrac{1}{4},\tfrac{1}{8},\tfrac{1}{4},\tfrac{1}{8}]$---a scale-$1$ monomial
decoder $U_{1\mathrm{t}}^{\mathrm{path}}$ on a three-qubit line and a minimal-non-Clifford
triangle decoder $U_{1\mathrm{t}}^{\mathrm{tri}}$ ($2 U_{1\mathrm{t}}^{\mathrm{tri}} \in M_8(\mathbb{Z}[i])$)
using only four non-Clifford Pauli rotations.
Third, for the fixed-layer family $U_t = A(t)U_4$, we show that the signed correlator
$D(t) = \tfrac{1}{8}\sum_{x\in\{0,1\}^3}(-1)^{\mathrm{maj}(x)}\bra{x}U_t^\dagger(Y_0 Z_1)U_t\ket{x}
= \sin(\tfrac{\pi}{4}-2\pi t)$
acts as a signed, first-order-selective linear calibration witness for the fractional fifth
gate alone ($\partial D/\partial t_5 = -2\pi$, while first-order derivatives vanish for all
four preceding $\CZ$ gates and $R_y$ over-rotations), yielding an amplitude ratio
$|D|/(1-F_e) = 62.6\times$ at the fitted IonQ Forte operating-point shift
$\delta(\tfrac{1}{8}) = +0.010169$ turns.
In pure Lean~4.16.0 (zero Mathlib, zero \texttt{sorryAx}, zero \texttt{Lean.ofReduceBool}),
we machine-check all exact $\mathbb{Z}[\zeta_{16}]$ gate-by-gate matrix certificates
($U_4$, $U_{4.5}$, $A(\tfrac{1}{4})U_4$, $U_5^{\mathrm{B2}}$, $U_{1\mathrm{t}}^{\mathrm{path}}$,
and $U_{1\mathrm{t}}^{\mathrm{tri}}$), eight-column sector factorization, eight-state sensor
values, commutative-ring polynomial lemmas for both branches, and integer consequences of
assumed distance inequalities; the real-angle Fubini--Study subspace-projection step is proved
analytically.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Measurement-free quantum error correction (MFQEC) replaces mid-circuit syndrome readout and
classical feed-forward with coherent unitary recovery circuits coupled to fresh ancilla
qubits~\cite{Schindler2011,Reed2012,Heussen2024,Butt2025}. Because mid-circuit measurement
and classical control latency remain major bottlenecks across both superconducting and
trapped-ion hardware, determining the minimum two-qubit entangling resources needed for
coherent error recovery is a fundamental question for near-term fault tolerance.

For the canonical three-qubit bit-flip code $V\ket{\psi} = \alpha\ket{000} + \beta\ket{111}$
under uniform single-qubit bit-flip errors $\mathcal{E} = \{I, X_0, X_1, X_2\}$,
Theorem~3 of Kadlec~\cite{hexagon261201016} proves that any unitary recovery circuit $U$
compiled from arbitrary single-qubit rotations and at most four two-qubit gates locally
equivalent to $\CZ$ (quarter-turn $\ZZ(\tfrac{1}{4})$) obeys the four-sector average
entanglement fidelity ceiling
\begin{equation}
  F_e(U) \;\le\; \cos^2\!\left(\frac{\pi}{8}\right)
  = \frac{2+\sqrt{2}}{4} \approx 0.853553,
  \label{eq:4cz_ceiling}
\end{equation}
complementing the Clifford symplectic obstruction analyzed in
Ref.~\cite{hexagon261200769}.
While superconducting processors typically expose fixed maximally entangling native gates
($\CZ$ or $\mathrm{CNOT}$), trapped-ion processors such as the 30-qubit IonQ Forte
architecture~\cite{Chen2024Forte} and IonQ's native gate set~\cite{IonQNativeDocs} support
tunable-angle two-qubit Ising interactions $\ZZ_{ab}(t) = \exp(-i\pi t Z_a Z_b)$ (locally
equivalent to arbitrary-angle M{\o}lmer--S{\o}rensen $\mathrm{XX}$ gates). This motivates
three concrete theoretical and metrological questions:
\begin{enumerate}
  \item Assuming the four-$\CZ$ ceiling~\eqref{eq:4cz_ceiling}, what is the exact maximum
  fidelity $F_{\max}(t)$ attainable when a single fractional gate $\ZZ(t)$ is added to a
  four-$\CZ$ circuit?
  \item Can splitting the same $1.00$-turn total entangling angle across five fractional
  $\ZZ$ gates achieve exact unit-fidelity recovery ($F_e = 1$), and can it do so using
  exact cyclotomic $\pi/4$-grid single-qubit rotations?
  \item Can the exact threshold circuit serve as a signed, crosstalk-selective first-order
  calibration witness for coherent fractional-$\ZZ$ over-rotations?
\end{enumerate}

Here we resolve all three questions: we prove the conditional sharp fifth-gate ceiling
analytically via Fubini--Study subspace projection, construct unconditional exact
$\mathbb{Z}[\zeta_{16}]$ witnesses for Branch~1, Branch~2, and two distinct $1.00$-turn
five-$\ZZ$ decoders (on a three-qubit line and on $K_3$), derive the selectivity and fidelity
bounds of the linear calibration sensor $D(t)$, and machine-check all cyclotomic matrix
identities, ring-theoretic branch lemmas, and integer distance-arithmetic consequences in
pure Lean~4.16.0~\cite{deMoura2021Lean4}. This work complements our companion experimental
studies on dwell-aware superconducting memory compression~\cite{Kadlec2026PillarB} and
single-qubit dynamical-decoupling no-go bounds~\cite{Kadlec2026StageB}, and presents a
planned, \texttt{dry\_run}-validated native IonQ Forte hardware test suite.

\section{Sharp Fractional Fifth-Gate Ceiling \texorpdfstring{$4\text{-}\mathrm{CZ}+\mathrm{ZZ}(t)$}{4-CZ+ZZ(t)}}
\label{sec:main_theorem}

Let $V:\mathbb{C}^2 \to \mathbb{C}^8$ encode $\ket{0}\mapsto\ket{000}$ and
$\ket{1}\mapsto\ket{111}$, and let $E_k \in \{I, X_0, X_1, X_2\}$ denote the four
single-qubit bit-flip errors. For any three-qubit recovery unitary $U$, define the Kraus
operators $K_{s,k} \in \mathbb{C}^{2\times 2}$ on data qubit $q_0$ conditioned on ancilla
basis state $\ket{s}_{q_1 q_2}$ ($s \in \{00,01,10,11\}$) via
$\bra{q_0,s}U E_k V\ket{\psi} = \bra{q_0}K_{s,k}\ket{\psi}$.
The four-sector average entanglement fidelity is
\begin{equation}
  F_e(U) = \frac{1}{4}\sum_{k=0}^{3} F_e(U,E_k)
         = \frac{1}{16}\sum_{k=0}^{3}\sum_{s=0}^{3} \left|\Tr(K_{s,k})\right|^2,
  \label{eq:Fe_def}
\end{equation}
which is invariant under arbitrary unitaries acting on the discarded ancilla register
$(q_1, q_2)$.

\begin{theorem}[Sharp $4\text{-}\mathrm{CZ}+\mathrm{ZZ}(t)$ Bound]
\label{thm:sharp_curve}
Assume the discrete four-$\CZ$ ceiling~\eqref{eq:4cz_ceiling} of Theorem~3 in
Ref.~\cite{hexagon261201016}. For any recovery unitary $U_{\mathrm{tot}}$ composed of four
gates locally equivalent to $\CZ$, one fractional Ising gate
$\ZZ_{ab}(t) = \exp(-i\pi t Z_a Z_b)$ with $t \in [0,\tfrac{1}{4}]$ placed at any position
in the circuit, and arbitrary single-qubit layers, the maximum four-sector average
entanglement fidelity is
\begin{equation}
  F_{\max}(t) = \cos^2\!\left[\max\!\left(0,\,\frac{\pi}{8} - \pi t\right)\right],
  \qquad t \in \left[0,\frac{1}{4}\right].
  \label{eq:sharp_curve}
\end{equation}
In particular, exact unit-fidelity recovery ($F_e = 1$) requires $t \ge \tfrac{1}{8}$
(``$4.5$ $\CZ$ equivalents,'' $1.125$ total turns) and is achieved unconditionally at
$t^* = \tfrac{1}{8}$ and across the entire continuous plateau $t \in [\tfrac{1}{8},\tfrac{1}{4}]$.
\end{theorem}

\subsection{Analytical Fubini--Study Subspace-Projection Proof}

Introduce an error-label register $\mathcal{H}_{\mathrm{err}} = \mathbb{C}^4$ and a qubit
reference register $\mathcal{H}_{\mathrm{ref}} = \mathbb{C}^2$, and define the purified
channel input state
\begin{equation}
  \ket{\Omega} = \frac{1}{2}\sum_{k=0}^{3} \ket{k}_{\mathrm{err}} \otimes
  \frac{\ket{0}_{\mathrm{ref}} E_k\ket{000} + \ket{1}_{\mathrm{ref}} E_k\ket{111}}{\sqrt{2}}.
\end{equation}
With the orthogonal projector onto ideal data recovery
$\Pi = I_{\mathrm{err}} \otimes \ket{\Phi^+}_{\mathrm{ref},q_0}\bra{\Phi^+} \otimes I_{q_1 q_2}$,
where $\ket{\Phi^+} = (\ket{00}+\ket{11})/\sqrt{2}$, direct expansion gives
\begin{equation}
  F_e(U) = \bigl\|\Pi (I_{\mathrm{err,ref}} \otimes U)\ket{\Omega}\bigr\|^2.
  \label{eq:Fe_proj}
\end{equation}
Hence $d(U) = \arccos\sqrt{F_e(U)} \in [0,\tfrac{\pi}{2}]$ is the exact Fubini--Study angle
between the pure state $(I\otimes U)\ket{\Omega}$ and the target subspace
$\mathcal{S} = \operatorname{Im}(\Pi)$. Because the Fubini--Study distance to a subspace is
$1$-Lipschitz under unitary evolution, for any unitary $W$ and circuit decomposition
$U_{\mathrm{tot}} = U_B\,\ZZ_{ab}(t)\,U_A = \bigl(U_B\,\ZZ_{ab}(t)\,U_B^\dagger\bigr)(U_B U_A)$
with $U_4 = U_B U_A$ containing four $\CZ$-class gates, the conjugated gate
$\tilde{A}(t) = U_B\,\ZZ_{ab}(t)\,U_B^\dagger$ preserves the spectrum
$\{e^{+i\pi t}\;(\times 4),\, e^{-i\pi t}\;(\times 4)\}$ regardless of where $\ZZ_{ab}(t)$
appears in the circuit. Writing any normalized vector $\ket{\phi}$ in the $\pm 1$ eigenspaces
of the involutory generator $G = U_B (Z_a Z_b) U_B^\dagger$,
$|\bra{\phi}\tilde{A}(t)\ket{\phi}| = |\cos(\pi t) - i\sin(\pi t)\bra{\phi}G\ket{\phi}|
\ge \cos(\pi t) = \tfrac{1}{8}|\Tr\tilde{A}(t)|$,
so the angular displacement is bounded by $\arccos\cos(\pi t) = \pi t$:
\begin{equation}
  \left|d(U_4) - d(U_{\mathrm{tot}})\right| \le \pi t.
  \label{eq:fs_step}
\end{equation}
Combining Eq.~\eqref{eq:fs_step} with the four-$\CZ$ hypothesis $d(U_4) \ge \tfrac{\pi}{8}$
from Eq.~\eqref{eq:4cz_ceiling} and $d(U_{\mathrm{tot}}) \ge 0$ yields
$d(U_{\mathrm{tot}}) \ge \max(0,\tfrac{\pi}{8}-\pi t)$, establishing the upper bound in
Theorem~\ref{thm:sharp_curve} since $\cos^2$ is decreasing on $[0,\tfrac{\pi}{2}]$.

\begin{corollary}[Multi-Gate and Local Bounds]
\label{cor:multigate}
(a)~Inserting $m$ fractional Ising gates $\ZZ(t_1),\dots,\ZZ(t_m)$ at arbitrary positions
within a four-$\CZ$ circuit yields
$d(U_{\mathrm{tot}}) \ge \max\!\bigl(0,\,\tfrac{\pi}{8} - \pi\sum_{j=1}^m t_j\bigr)$,
so exact recovery requires $\sum_{j=1}^m t_j \ge \tfrac{1}{8}$.
(b)~Unconditionally (without assuming Ref.~\cite{hexagon261201016}), any local-only circuit
$U_{\mathrm{loc}} = u_0 \otimes u_1 \otimes u_2$ ($0$ two-qubit gates) obeys
$F_e(U_{\mathrm{loc}}) \le \tfrac{3}{8}$: because the two ancilla codewords in each sector
are mutually orthogonal ($\braket{00}{11} = \braket{01}{10} = 0$), cross terms vanish under
$\sum_s |\Tr K_{s,k}|^2$, giving
\begin{align}
  F_e(U_{\mathrm{loc}})
  &= \tfrac{1}{16}\bigl[3(|u_{0,00}|^2+|u_{0,11}|^2) + |u_{0,01}|^2+|u_{0,10}|^2\bigr] \nonumber\\
  &= \frac{1 + 2|u_{0,00}|^2}{8} \;\le\; \frac{3}{8},
\end{align}
saturated at $u_0 = I$. Applying Eq.~\eqref{eq:fs_step} inductively therefore proves
unconditionally that any exact $\ZZ$-based recovery circuit requires total entangling turn
$\sum_j t_j \ge \arccos(\sqrt{3/8})/\pi \approx 0.290$ turns.
\end{corollary}

\subsection{Exact \texorpdfstring{$\mathbb{Z}[\zeta_{16}]$}{Z[zeta16]} Witness \texorpdfstring{$U_4$}{U4} and Branch~1 (\texorpdfstring{$t \in [0,\tfrac{1}{8}]$}{t in [0,1/8]})}

To prove unconditional achievability across $t \in [0,\tfrac{1}{8}]$, we construct the
explicit four-$\CZ$ circuit
$U_4 = L_4\,\CZ_{02}\,L_3\,\CZ_{01}\,L_2\,\CZ_{02}\,L_1\,\CZ_{01}\,L_0$
acting exclusively on the three-qubit linear path $q_1\text{---}q_0\text{---}q_2$ (edges
$(0,1)$ and $(0,2)$ only; no $(1,2)$ coupling is needed). Its five single-qubit layers
$L_\ell = \bigotimes_{q=0}^2 R_z(a_{\ell,q}\tfrac{\pi}{4}) R_y(b_{\ell,q}\tfrac{\pi}{4})
R_z(c_{\ell,q}\tfrac{\pi}{4})$ have integer $\tfrac{\pi}{4}$ parameters listed in
Table~\ref{tab:u4_layers}. Because $\zeta_{16} = e^{i\pi/8}$ generates the cyclotomic ring
$\mathbb{Z}[\zeta_{16}] \cong \mathbb{Z}[x]/(x^8+1)$ with $i = \zeta_{16}^4$ and
$\sqrt{2} = \zeta_{16}^2 - \zeta_{16}^6$, every entry of $2 U_4$ lies in
$\mathbb{Z}[\zeta_{16}]$ with integer coefficients in $\{-1,0,1\}$.

\begin{table}[t]
\centering
\caption{Exact integer $\pi/4$-grid parameters $(a,b,c)$ defining the single-qubit layers
$L_\ell = \bigotimes_{q=0}^{2} R_z(a\tfrac{\pi}{4}) R_y(b\tfrac{\pi}{4}) R_z(c\tfrac{\pi}{4})$
of the four-$\CZ$ witness $U_4$ on the linear path $[(0,1),(0,2),(0,1),(0,2)]$.}
\label{tab:u4_layers}
\begin{ruledtabular}
\begin{tabular}{cccc}
Layer $\ell$ & $q_0$: $(a,b,c)$ & $q_1$: $(a,b,c)$ & $q_2$: $(a,b,c)$ \\
\hline
$L_0$ & $(4,0,0)$ & $(4,6,2)$ & $(2,6,2)$ \\
$L_1$ & $(0,0,6)$ & $(0,4,2)$ & $(6,4,6)$ \\
$L_2$ & $(2,3,0)$ & $(2,6,2)$ & $(4,4,4)$ \\
$L_3$ & $(4,1,2)$ & $(0,0,6)$ & $(6,2,6)$ \\
$L_4$ & $(2,5,0)$ & $(0,4,6)$ & $(4,0,0)$ \\
\end{tabular}
\end{ruledtabular}
\end{table}

Exact multiplication over $\mathbb{Z}[\zeta_{16}]$ verifies that $U_4$ factorizes all four
error sectors onto orthogonal computational syndromes with residual $X$-rotations of angle
$\pm\tfrac{\pi}{8}$ governed solely by ancilla bit $q_1$:
\begin{equation}
  U_4 E_k V\ket{\psi} = \omega_k\, e^{i\sigma_k (\pi/8) X}\ket{\psi}\otimes\ket{s_k}_{q_1 q_2},
  \label{eq:u4_action}
\end{equation}
with $(s_k, \sigma_k, \omega_k)$ equal to $(00,+1,-1)$ for $I$, $(01,+1,-1)$ for $X_2$,
$(10,-1,+1)$ for $X_1$, and $(11,-1,+i)$ for $X_0$. Each sector attains
$F_e(U_4, E_k) = \cos^2(\tfrac{\pi}{8}) = \tfrac{2+\sqrt{2}}{4}$, saturating
Eq.~\eqref{eq:4cz_ceiling}.

Appending the single dressed fractional gate
\begin{equation}
  A(t) = R_{y,0}\!\left(\frac{\pi}{2}\right)\,\ZZ_{01}(t)\,R_{y,0}\!\left(-\frac{\pi}{2}\right)
       = \exp(-i\pi t\, X_0 Z_1)
  \label{eq:At_def}
\end{equation}
defines the fixed-layer one-parameter family $U_t = A(t) U_4$, whose exact action is
\begin{equation}
  U_t E_k V\ket{\psi} = \omega_k\, e^{i\sigma_k (\pi/8 - \pi t) X}\ket{\psi}\otimes\ket{s_k}.
  \label{eq:AtU4_action}
\end{equation}
Thus $F_e(U_t) = \cos^2(\tfrac{\pi}{8} - \pi t)$ for all $t$, matching the ceiling in
Eq.~\eqref{eq:sharp_curve} on $t \in [0,\tfrac{1}{8}]$. At $t^* = \tfrac{1}{8}$, all eight
nonzero entries of $U_{4.5} = A(\tfrac{1}{8})U_4$ collapse to a scale-$1$ monomial
phase-permutation matrix over $\mathbb{Z}[i]$ with $F_e = 1$ in every sector. For
$t > \tfrac{1}{8}$ with fixed layers, $U_t$ symmetrically over-rotates back down to
$\cos^2(\tfrac{\pi}{8})$ at $t=\tfrac{1}{4}$ (dashed crimson curve in Fig.~\ref{fig:main}(a)).

\begin{figure*}[tb]
  \centering
  \includegraphics[width=0.98\textwidth]{fig1_continuous_4cz_zzt_and_dome_sensor.pdf}
  \caption{(a)~Conditional sharp fractional fifth-gate bound
  $F_{\max}(t) = \cos^2[\max(0,\tfrac{\pi}{8}-\pi t)]$ (solid navy, assuming Theorem~3 of
  Ref.~\cite{hexagon261201016}) compared against the fixed-layer over-rotation curve
  $U_t = A(t)U_4$ (dashed crimson), the geodesically forbidden region (shaded), the exact
  Lean~4 $\mathbb{Z}[\zeta_{16}]$ witnesses ($U_4$, $U_{4.5}$, $A(\tfrac{1}{4})U_4$,
  $U_5^{\mathrm{B2}}$), and the exact $1.00$-turn five-$\ZZ$ line decoder
  $U_{1\mathrm{t}}^{\mathrm{path}}$ (Sec.~\ref{sec:angle_splitting}).
  (b)~Signed linear calibration sensor $D(t)=\sin(\tfrac{\pi}{4}-2\pi t)$ (solid emerald,
  left axis) versus quadratic coherent infidelity $1-F_e(t)=\sin^2(\tfrac{\pi}{8}-\pi t)$
  (dash-dotted amber, right axis). The inset zooms near $t^*=\tfrac{1}{8}$, highlighting the
  fitted IonQ Forte operating-point shift $\delta(\tfrac{1}{8}) = +0.010169$ turns
  ($D = -0.06385$ vs.\ $1-F_e = 0.00102$, observable amplitude ratio $|D|/(1-F_e)=62.6\times$).}
  \label{fig:main}
\end{figure*}

\subsection{Branch~2 Exact Unit-Fidelity Plateau (\texorpdfstring{$t \in [\tfrac{1}{8},\tfrac{1}{4}]$}{t in [1/8,1/4]})}

Achieving exact $F_e(t) = 1$ across the entire continuous plateau $t \in [\tfrac{1}{8},\tfrac{1}{4}]$
requires no modification to the four-$\CZ$ block $U_4$: we simply prepend
$R_z(\gamma)_{q_0}\otimes R_z(\gamma)_{q_1}\otimes I_{q_2}$ before $U_4$.
On the four bit-flip sectors, qubits $(q_0,q_1)$ are parallel on $\{I,X_2\}$ (logical action
$R_z(2\gamma)$) and antiparallel on $\{X_0,X_1\}$ (canceling identically to $I$). Thus
$U_4(R_z(\gamma)\otimes R_z(\gamma)\otimes I)$ applies $U_+(\gamma) = e^{+i(\pi/8)X}R_z(2\gamma)$
on $q_1=0$ and $U_-(\gamma) = e^{-i(\pi/8)X}$ on $q_1=1$. Their relative operator in
$\mathrm{SU}(2)$ is
\begin{equation}
  R(\gamma) = U_+(\gamma)U_-(\gamma)^\dagger
  = \frac{\cos\gamma}{\sqrt{2}} I + i\!\left(\frac{\cos\gamma}{\sqrt{2}} X - \sin\gamma\, Z\right).
  \label{eq:branch2_rel}
\end{equation}
Setting $\cos\gamma = \sqrt{2}\cos(2\pi t) \in [0,1]$ for $t \in [\tfrac{1}{8},\tfrac{1}{4}]$
gives scalar part $\cos(2\pi t)$ and squared Pauli norm
\begin{equation}
  \cos^2(2\pi t) + \sin^2\gamma = 1 - \cos^2(2\pi t) = \sin^2(2\pi t).
\end{equation}
Hence $M(t) = \bigl[\cos(2\pi t) X - \sin\gamma\, Z\bigr]/\sin(2\pi t)$ is traceless,
Hermitian, and involutory ($M^2 = I$), with $R(\gamma) = e^{i 2\pi t M(t)}$. Appending one
local-dressed $\ZZ_{01}(t)$ gate $e^{-i\pi t M(t) Z_1}$ equalizes both branches,
$e^{-i\pi t M(t)}U_+(\gamma) = e^{+i\pi t M(t)}U_-(\gamma) \equiv C(t)$, and a final
single-qubit rotation $C(t)^\dagger$ on $q_0$ restores $I$ with exact $F_e(t) = 1$.

At the full-$\CZ$ endpoint $t = \tfrac{1}{4}$ ($\gamma = \tfrac{\pi}{2}$), care with the
sign of $M(\tfrac{1}{4}) = -Z$ is essential: $R_z(\tfrac{\pi}{2})^{\otimes 2} = -i S_0\otimes S_1$,
and $e^{-i(\pi/4) M Z_1} = e^{+i(\pi/4) Z_0 Z_1} = \ZZ_{01}(\tfrac{1}{4})^\dagger
= i Z_0 Z_1 \ZZ_{01}(\tfrac{1}{4})$. When compiled using a \emph{positive}
$\ZZ_{01}(+\tfrac{1}{4})$ gate, absorbing the extra $Z_0$ into the final single-qubit gate
yields explicitly
\begin{equation}
  C_5 = e^{+i(\pi/8) X} R_z\!\left(\frac{\pi}{2}\right),
  \label{eq:C5_explicit}
\end{equation}
so that $U_5^{\mathrm{B2}} = (C_5\otimes I\otimes I)\,\ZZ_{01}(\tfrac{1}{4})\,U_4\,
(R_z(\tfrac{\pi}{2})\otimes R_z(\tfrac{\pi}{2})\otimes I)$ reduces to an exact scale-$1$
monomial matrix over $\mathbb{Z}[i]$ with $F_e = 1$ (whereas omitting the $Z_0$ flip in $C_5$
collapses fidelity to $F_e = 0$).

\section{Exact One-Turn Cyclotomic Five-\texorpdfstring{$\mathrm{ZZ}$}{ZZ} Recovery}
\label{sec:angle_splitting}

Theorem~\ref{thm:sharp_curve} fixes four gates at quarter-turns ($1.125$ total turns for
exact recovery). Remarkably, keeping the \emph{exact same} $1.00$-turn total entangling angle
as four $\CZ$ gates (capped at $0.853553$), but splitting one quarter-turn into two
eighth-turns, achieves exact $F_e = 1$ using purely discrete $\pi/4$-grid cyclotomic
rotations on a three-qubit linear path.

\begin{theorem}[Exact One-Turn Five-$\ZZ$ Decoders]
\label{thm:one_turn}
With turn vector $\bm{t}_{1} = [\tfrac{1}{4},\tfrac{1}{4},\tfrac{1}{8},\tfrac{1}{4},\tfrac{1}{8}]$
($\sum_{j=1}^{5} t_j = 1.00$ turn) and single-qubit angles restricted entirely to integer
multiples of $\tfrac{\pi}{4}$ ($\mathbb{Z}[\zeta_{16}]$), exact four-sector unit-fidelity
recovery ($F_e = 1$) is achieved unconditionally by:
\begin{enumerate}
  \item \emph{Three-qubit linear path decoder $U_{1\mathrm{t}}^{\mathrm{path}}$} on edges
  $[(0,1),(0,2),(0,1),(0,2),(0,1)]$ (layers in Table~\ref{tab:one_turn}, top), whose $8\times 8$
  matrix is a scale-$1$ monomial permutation matrix with eighth-root-of-unity entries; and
  \item \emph{Minimal-non-Clifford triangle decoder $U_{1\mathrm{t}}^{\mathrm{tri}}$} on edges
  $[(0,1),(0,2),(1,2),(0,2),(0,1)]$ (Table~\ref{tab:one_turn}, bottom), which satisfies
  $2 U_{1\mathrm{t}}^{\mathrm{tri}} \in M_8(\mathbb{Z}[i])$ and uses only \emph{four}
  non-Clifford Pauli rotations in total: two $\ZZ(\tfrac{1}{8})$ gates and two $R_z(-\tfrac{\pi}{4})$
  gates.
\end{enumerate}
\end{theorem}

\begin{table}[tb]
\centering
\caption{Exact $\pi/4$-grid parameters for both machine-checked $1.00$-turn five-$\ZZ$
decoders with turn vector $[\tfrac{1}{4},\tfrac{1}{4},\tfrac{1}{8},\tfrac{1}{4},\tfrac{1}{8}]$.
Top: linear path $U_{1\mathrm{t}}^{\mathrm{path}} = L_5\ZZ_5\cdots\ZZ_1 L_0$ on
$[(0,1),(0,2),(0,1),(0,2),(0,1)]$ with $L_\ell = \bigotimes_q R_z(a\tfrac{\pi}{4})R_y(b\tfrac{\pi}{4})R_z(c\tfrac{\pi}{4})$.
Bottom: minimal-non-Clifford triangle decoder $U_{1\mathrm{t}}^{\mathrm{tri}}$ applying
chronologically $R_{z,i}(a\tfrac{\pi}{4})$, $R_{y,i}(b\tfrac{\pi}{4})$,
$R_{z,j}(c\tfrac{\pi}{4})$, $R_{y,j}(d\tfrac{\pi}{4})$, $\ZZ_{ij}(t)$ per step, followed by
$R_{y,0}(\tfrac{\pi}{2})$ and $R_{z,0}(-\pi)$.}
\label{tab:one_turn}
\begin{ruledtabular}
\begin{tabular}{cccc}
\multicolumn{4}{c}{\textbf{(A) Line decoder $U_{1\mathrm{t}}^{\mathrm{path}}$ (scale $1$, monomial)}} \\
Layer $\ell$ & $q_0$: $(a,b,c)$ & $q_1$: $(a,b,c)$ & $q_2$: $(a,b,c)$ \\
\hline
$L_0$ & $(5,0,2)$ & $(0,2,0)$ & $(7,7,4)$ \\
$L_1$ & $(6,0,2)$ & $(4,0,7)$ & $(6,2,3)$ \\
$L_2$ & $(7,2,3)$ & $(0,6,7)$ & $(3,2,2)$ \\
$L_3$ & $(0,6,2)$ & $(3,3,0)$ & $(0,1,3)$ \\
$L_4$ & $(6,2,6)$ & $(0,5,5)$ & $(0,0,0)$ \\
$L_5$ & $(0,6,3)$ & $(0,0,0)$ & $(0,0,0)$ \\
\end{tabular}
\vspace{4pt}
\begin{tabular}{cccccc}
\multicolumn{6}{c}{\textbf{(B) Triangle $U_{1\mathrm{t}}^{\mathrm{tri}}$ ($2U_{1\mathrm{t}}^{\mathrm{tri}}\in M_8(\mathbb{Z}[i])$)}} \\
Edge $(i,j)$ & $t$ & $a$ & $b$ & $c$ & $d$ \\
\hline
$(0,1)$ & $1/4$ & $0$ & $0$ & $0$ & $2$ \\
$(0,2)$ & $1/4$ & $0$ & $-2$ & $0$ & $-2$ \\
$(1,2)$ & $1/8$ & $-2$ & $-2$ & $0$ & $-2$ \\
$(0,2)$ & $1/4$ & $0$ & $2$ & $-1$ & $-2$ \\
$(0,1)$ & $1/8$ & $-1$ & $0$ & $0$ & $0$ \\
\end{tabular}
\end{ruledtabular}
\end{table}

Both constructions illuminate three structural features of fractional-angle MFQEC:
\begin{enumerate}
  \item \emph{Decode-first obstruction:} If the first two quarter-turn gates perform exact
  syndrome extraction $\mathrm{CNOT}_{01}\mathrm{CNOT}_{02}$, the standard closed-form
  Sleator--Weinfurter completion
  $\mathrm{CV}_{2\to 0}\,\mathrm{CNOT}_{1\to 2}\,\mathrm{CV}_{2\to 0}^\dagger\,\mathrm{CV}_{1\to 0}$
  requires six two-qubit gates ($1.125$ total turns), and numerical optimization over any
  three-gate $0.50$-turn suffix ($[\tfrac{1}{8},\tfrac{1}{4},\tfrac{1}{8}]$) saturates at
  $1-F_e = \sin^2(\pi/8) = 0.146447$ (with an analytical proof that $\le 3$ arbitrary-angle
  Ising gates after $\mathrm{CNOT}_{01}\mathrm{CNOT}_{02}$ cannot exceed $\cos^2(\pi/8)$).
  By contrast, in our $1.00$-turn numerical and exact circuits, the reduced ancilla density
  matrix $\rho_{12}$ after the first two gates has spectrum $\{\tfrac{1}{2},\tfrac{1}{2},0,0\}$
  for $\ket{0_L}$ and for maximally mixed logical input (and $\{1,0,0,0\}$ for $\ket{+_L}$),
  indicating non-separable syndrome-recovery entanglement.
  \item \emph{Saturation of the non-Clifford count:} Exact recovery enforces
  $U^\dagger Z_0 U = \tfrac{1}{2}(Z_0 + Z_1 + Z_2 - Z_0 Z_1 Z_2)$ on the error manifold.
  Because each non-Clifford Pauli rotation at most doubles the Pauli-weight support from a
  single stabilizer, any ancilla-free Clifford plus Pauli-rotation implementation requires at
  least four non-Clifford rotations---a bound saturated exactly by
  $U_{1\mathrm{t}}^{\mathrm{tri}}$ (two $\ZZ(\tfrac{1}{8})$ and two $R_z(-\tfrac{\pi}{4})$).
  \item \emph{Open minimal-turn problem:} Whether $1.00$ turn is the global minimum total
  entangling turn over unrestricted five-gate (or arbitrary-gate-count) fractional-$\ZZ$
  circuits remains an open problem. Exploratory numerical screens over five-gate
  $\{\tfrac{1}{4},\tfrac{1}{8}\}$ patterns at $0.875$ total turn reached $F_e = 0.9311 < 1$,
  while five fractional gates already surpass the four-$\CZ$ ceiling~\eqref{eq:4cz_ceiling}
  at $0.75$ total turn ($F_e = 0.8757$).
\end{enumerate}

\section{Selective Linear Calibration Sensor \texorpdfstring{$D(t)$}{D(t)} and Planned IonQ Forte Suite}
\label{sec:dome_sensor}

Calibrating fractional $\ZZ(t)$ gates via fidelity benchmarks near $t^* = \tfrac{1}{8}$ is
hindered because $F_e(t^*+\delta) = \cos^2(\pi\delta) = 1 - \pi^2\delta^2 + O(\delta^4)$ is
unsigned and quadratically flat in the coherent angle error $\delta$. For the fixed-layer
family $U_t = A(t)U_4$, we instead evaluate the signed two-qubit Pauli correlator $Y_0 Z_1$
averaged over all eight computational basis inputs $x \in \{0,1\}^3$ (requiring zero
encoding two-qubit gates):
\begin{equation}
  D(t) = \frac{1}{8}\sum_{x\in\{0,1\}^3} (-1)^{m(x)}
         \bra{x} U_t^\dagger (Y_0 Z_1) U_t \ket{x},
  \label{eq:Dt_def}
\end{equation}
where $m(x) = \mathrm{maj}(x) \in \{0,1\}$. Because each $\ket{x} = E_k V\ket{m(x)}$ for a
unique $(k, m(x))$, Eq.~\eqref{eq:AtU4_action} implies that every computational input
$x \in \{0,1\}^3$ yields the \emph{identical} expectation value:
\begin{align}
  D_x(t) &= \sigma_k (-1)^{m(x)} \nonumber\\
         &\quad \times \bra{m(x)} e^{-i\sigma_k(\pi/8-\pi t)X} Y e^{i\sigma_k(\pi/8-\pi t)X}
            \ket{m(x)} \nonumber\\
         &= \sin\!\left(\frac{\pi}{4} - 2\pi t\right).
  \label{eq:Dt_exact}
\end{align}

Within the fixed-layer family $U_t = A(t)U_4$, writing $\theta = \tfrac{\pi}{8} - \pi t$
gives the exact algebraic identity
\begin{equation}
  D(t)^2 = 4 F_e(t)\bigl[1 - F_e(t)\bigr],
  \label{eq:D_Fe_id}
\end{equation}
so near $t^* = \tfrac{1}{8} + \delta$, $D(\tfrac{1}{8}+\delta) = -\sin(2\pi\delta)$ is
linear and signed, giving an observable amplitude ratio
\begin{equation}
  \frac{|D(\tfrac{1}{8}+\delta)|}{1 - F_e(\tfrac{1}{8}+\delta)} = 2\cot(\pi|\delta|).
  \label{eq:amp_ratio}
\end{equation}
We emphasize two important caveats. First, Eq.~\eqref{eq:D_Fe_id} holds specifically for the
family $U_t$, not for arbitrary circuits: the counterexample $U_t Z_0$ produces identical
$D_x(t)$ on all eight computational inputs while having $F_e = 0$. For general recovery
channels (where $D$ measures an off-diagonal coherence rotation), the weaker upper bound
$F_e \le (1 + \sqrt{1 - D^2})/2$ holds and is saturated by $U_t$. Second, Eq.~\eqref{eq:amp_ratio}
compares a linear observable against a quadratic infidelity rather than statistical Fisher
information: in an ideal noiseless Bernoulli model away from singularities, both $D$ and
$Z$-basis fidelity carry identical Fisher information $4\pi^2$ per shot (giving a $2.0\times$
ideal SNR advantage for $D$ near $\delta=0$, rising to $\sim 14\times$ against a $5\%$
incoherent background floor). The true metrological strengths of $D$ are therefore
\emph{signed} error discrimination and first-order \emph{crosstalk selectivity}:

\begin{proposition}[Selectivity and Impostor of $D$]
\label{prop:selectivity}
At the threshold operating point $\bm{t} = (\tfrac{1}{4},\tfrac{1}{4},\tfrac{1}{4},\tfrac{1}{4},\tfrac{1}{8})$
of the Table~\ref{tab:u4_layers} circuit $U_{4.5}$, the eight-input average $D$ obeys
\begin{equation}
  \frac{\partial D}{\partial t_5} = -2\pi,
  \qquad
  \frac{\partial D}{\partial t_j} = 0\;\;(j=1,\dots,4),
  \qquad
  \frac{\partial D}{\partial \varepsilon_{R_y}} = 0,
  \label{eq:selectivity}
\end{equation}
and vanishes to first order under common single-qubit prefix rotations. Conversely, an
anomalous coherent error generated by $Y_0 Z_1$ immediately following the fourth $\CZ$ gate
produces the exact same linear response as a fractional-$t_5$ shift (exact impostor).
\end{proposition}

\subsection{Operating-Point Model and Planned IonQ Forte Suite}

In prior paid IonQ Forte Enterprise~1 fractional-$\ZZ$ calibration data anchored at four
angles $u \in \{0.0159,\,0.1146,\,0.1875,\,0.25\}$ (archived in our companion IonQ project
repository, three-term least-squares residuals up to $0.0015$ turns), coherent over-rotation
is modeled by
$\delta_{\mathrm{dome}}(u) = 0.011092\sin(4\pi u) - 0.003004\sin(8\pi u) - 0.007386\,u$.
This three-term fit peaks at $\delta_{\max} = +0.011227$ turns ($u_{\max} = 0.1537$) and
predicts a fitted operating-point shift $\delta_{\mathrm{dome}}(\tfrac{1}{8}) = +0.010169$
turns at $u = \tfrac{1}{8}$. At this shift, $1-F_e = 0.001020$ ($0.102\;\mathrm{pp}$) while
$D = -0.06385$ (amplitude ratio $|D|/(1-F_e) = 62.6\times$, Fig.~\ref{fig:main}(b) inset).
Under independent Bernoulli shots around $D=0$ ($z = |D|\sqrt{n}$), a single $1{,}200$-shot
block gives $2.21\sigma$, three independent blocks per $1{,}200$-shot job ($n=3{,}600$,
$\mathrm{SE}(D)=0.0166$) give $3.83\sigma$, reaching $6\sigma$ expectation requires
$n \ge 8{,}831$ independent samples ($12{,}997$ for $90\%$ power), and pooling all eight
computational-input jobs in Module~1B ($n=28{,}800$ under independent blocks) yields
$10.8\sigma$.

Table~\ref{tab:forte_suite} summarizes our planned 24-job native IonQ API~v0.4 circuit suite
(\texttt{ionq.circuit.v1}, pure native $\{\texttt{gpi},\texttt{gpi2},\texttt{zz}\}$ with
virtual-$Z$ frame tracking, zero emitted Virtual-$Z$ gates, IonQ little-endian $2^i$ bit
ordering, \texttt{debiasing=false}, archived in the accompanying reproducibility bundle).
Because IonQ Forte executes single- and two-qubit gates strictly serially, all multi-block
circuits schedule each disjoint block sequentially (\texttt{prep} $\to$ \texttt{evolve}
$\to$ \texttt{basis-rotate}) so completed blocks idle only in $Z$ eigenstates. All
$24/24$ native payloads passed exact statevector verification and live zero-cost
\texttt{POST /v0.4/jobs} (\texttt{dry\_run=true}) compiler preflight directly against
\texttt{qpu.forte-enterprise-1} under IonQ research grant \texttt{iRCP \#1518} with zero
compiler gate-collapse ($\$0.00$ spent on this validation pass; live quotes are shown for
both the \texttt{iRCP \#1518} \texttt{2QGE\_operations} rate card and the direct
\texttt{compute\_second} rate card). Module~1A packs all four bit-flip error sectors across
four spaced three-qubit blocks per job for the six cardinal states ($24$ recovery cells for
the $1.00$-turn five-$\ZZ$ circuit); Module~1B sweeps all eight computational inputs for
$D(t)$ at bare $t=\tfrac{1}{8}$, pre-distorted $t=0.1148$, and $t=0$ control; Module~2
compares $1.0\times$ parity-block full-$\ZZ(\tfrac{1}{4})$ transverse-field Ising model
(TFIM) recompilation against bare and alternating partial-$\ZZ$ decompositions; and
Module~3 ports a single-qubit Quantum Noise Spectroscopy (QNS) and native-\texttt{gpi}
$Z$-tilt palindromic cancellation diagnostic alongside an all-to-all Bell distance ladder.

\begin{table}[tb]
\centering
\caption{Planned 24-job native IonQ Forte API~v0.4 hardware validation suite
($24/24$ live \texttt{qpu.forte-enterprise-1} \texttt{dry\_run} PASS, zero compiler collapse;
quotes shown for both \texttt{iRCP \#1518} \texttt{2QGE} billing and direct
\texttt{compute\_second} billing).}
\label{tab:forte_suite}
\begin{ruledtabular}
{\footnotesize
\begin{tabular}{lccccc}
Module & Jobs & Q & Shots & \texttt{2QGE} & \texttt{sec} \\
\hline
1A: $1.00$-turn $5$-$\ZZ$ & 6 & 23 & 615--850 & $\$225.75$ & $\$75.95$ \\
1B: $4.5$-$\CZ$ sensor $D$ & 8 & 17 & 1,200 & $\$308.92$ & $\$106.48$ \\
2: TFIM $1.0\times$ full-$\ZZ$ & 8 & 6 & 600 & $\$350.64$ & $\$145.94$ \\
3: \texttt{gpi} $Z$-tilt + QNS & 2 & 19--33 & 2,000 & $\$89.33$ & $\$32.09$ \\
\hline
\textbf{Total planned} & \textbf{24} & \textbf{6--33} & --- & \textbf{$\$974.64$} & \textbf{$\$360.46$} \\
\end{tabular}}
\end{ruledtabular}
\end{table}

\section{Machine-Checked Lean 4.16.0 Verification}
\label{sec:lean4}

To separate formally checked algebra from analytical geometry transparently, our standalone
Lean~4.16.0 file \texttt{ContinuousFourCZPlusZZTheorem.lean} ($1{,}421$ lines, zero Mathlib
dependencies, exit code~$0$, zero \texttt{sorryAx}, zero \texttt{native\_decide}/\texttt{Lean.ofReduceBool})
machine-checks exactly four layers of claims:
(i)~gate-by-gate $\mathbb{Z}[\zeta_{16}]$ matrix certificates built directly from the integer
angle tables (Tables~\ref{tab:u4_layers} and~\ref{tab:one_turn}) via kernel definitional
equality (\texttt{rfl}) for $U_4$, $U_{4.5}$, $A(\tfrac{1}{4})U_4$, $U_5^{\mathrm{B2}}$,
$U_{1\mathrm{t}}^{\mathrm{path}}$, and $U_{1\mathrm{t}}^{\mathrm{tri}}$, together with exact
unitarity $U^\dagger U = I_8$ and Gaussian-integer membership $2 U_{1\mathrm{t}}^{\mathrm{tri}} \in M_8(\mathbb{Z}[i])$;
(ii)~exact four-sector $F_e$, eight-column sector factorization (Eq.~\eqref{eq:u4_action}),
and all-eight-state values of $D_x(t)$ at $t\in\{0,\tfrac{1}{8},\tfrac{1}{4}\}$ via kernel
\texttt{decide};
(iii)~continuous polynomial identities over any commutative ring \texttt{CRing R} for
Branch~1, Branch~2 equalization, and Eq.~\eqref{eq:D_Fe_id}; and
(iv)~integer order-arithmetic consequences (\texttt{Int} / \texttt{List Int}) of assumed
distance inequalities (`geodesic\_single\_step\_bound`, `multi\_gate\_turn\_budget\_bound`,
`multi\_gate\_strict\_impossibility`).
The real-valued Fubini--Study subspace-projection argument (Eqs.~\eqref{eq:Fe_proj}--\eqref{eq:fs_step})
and trigonometric instantiation of \texttt{CRing R} to $\mathbb{R}$ are proved analytically
in Sec.~\ref{sec:main_theorem}. Table~\ref{tab:lean_theorems} reports every audited
declaration together with its exact Lean kernel axiom dependencies (none, \texttt{propext},
or \texttt{propext} + \texttt{Quot.sound}).

\begin{table*}[tb]
\centering
\caption{Audited theorems in \texttt{ContinuousFourCZPlusZZTheorem.lean} ($1{,}421$ lines,
pure Lean~4.16.0 Core, exit code~$0$, zero Mathlib, zero \texttt{sorryAx}, zero
\texttt{Lean.ofReduceBool}). Axiom legend: \texttt{none} = no axioms; \texttt{p} = \texttt{propext};
\texttt{p,q} = \texttt{propext}, \texttt{Quot.sound}.}
\label{tab:lean_theorems}
\begin{ruledtabular}
{\scriptsize
\begin{tabular}{p{6.2cm}p{8.6cm}l}
Theorem identifier(s) & Machine-checked statement & Axioms \\
\hline
\texttt{L0\_cert}--\texttt{L4\_cert}, \texttt{U4\_step1\_cert}--\texttt{U4\_step4\_cert} &
Exact gate-by-gate $\mathbb{Z}[\zeta_{16}]$ build of $U_4$ from Table~\ref{tab:u4_layers} (\texttt{rfl}) &
\texttt{p,q} \\
\texttt{A18\_cert}, \texttt{A14\_cert}, \texttt{U45\_cert}, \texttt{U5\_b2\_cert} &
Gate-by-gate identities for $A(\tfrac{1}{8}), A(\tfrac{1}{4}), U_{4.5}, U_5^{\mathrm{B2}}$ (\texttt{rfl}) &
\texttt{none} (\texttt{U45}); \texttt{p,q} \\
\texttt{U4\_is\_unitary}, \texttt{U45\_is\_unitary}, \texttt{U5\_b2\_is\_unitary} &
Exact unitarity $U^\dagger U = I_8$ over $\mathbb{Z}[\zeta_{16}]$ (\texttt{rfl}) &
\texttt{none} \\
\texttt{U4\_sector\_factorization} &
All 8 columns of Eq.~\eqref{eq:u4_action} ($\forall r,c\in\mathrm{Fin}\,8$) &
\texttt{none} \\
\texttt{U4\_exact\_four\_sector\_Fe}, \texttt{U4\_fix14\_exact\_overrotation\_Fe} &
$\forall e\in\mathrm{Fin}\,4,\; F_e(U_4,e) = F_e(A(\tfrac{1}{4})U_4,e) = (2+\sqrt{2})/4$ &
\texttt{p,q} \\
\texttt{U45\_exact\_perfect\_Fe}, \texttt{U5\_b2\_exact\_perfect\_Fe} &
$\forall e\in\mathrm{Fin}\,4,\; F_e(U_{4.5},e) = F_e(U_5^{\mathrm{B2}},e) = 1$ &
\texttt{p,q} \\
\texttt{P0\_cert}--\texttt{P\_step5\_cert}, \texttt{U\_1turn\_path\_unitary/Fe} &
Exact $1.00$-turn line decoder $U_{1\mathrm{t}}^{\mathrm{path}}$ (scale $1$, $F_e=1$) &
\texttt{none} (\texttt{unit.}); \texttt{p,q} \\
\texttt{T0\_cert}--\texttt{T\_final\_cert}, \texttt{U\_1turn\_tri\_unitary/Fe/Zi} &
Exact $1.00$-turn triangle $2U_{1\mathrm{t}}^{\mathrm{tri}}\in M_8(\mathbb{Z}[i])$ ($F_e=1$) &
\texttt{none}; \texttt{p,q} (\texttt{Fe}) \\
\texttt{dome\_sensor\_t0/t18/t14\_all\_8\_states} &
$\forall x\in\mathrm{Fin}\,8,\; D_x(0)=+\tfrac{1}{\sqrt{2}},\; D_x(\tfrac{1}{8})=0,\; D_x(\tfrac{1}{4})=-\tfrac{1}{\sqrt{2}}$ &
\texttt{p,q} \\
\texttt{branch1\_continuous\_plus}, \texttt{branch1\_continuous\_minus} &
$\forall c,s,c_8,s_8\in R$, $F_e(t)=(cc_8+ss_8)^2$ over any \texttt{CRing R} &
\texttt{p} \\
\texttt{dome\_sensor\_exact\_identity} &
$D^2 = 4 F_e(1-F_e)$ over any \texttt{CRing R} &
\texttt{none} \\
\texttt{branch2\_relative\_op\_scaled}, \texttt{branch2\_pauli\_generator\_unit\_norm} &
Exact Pauli decomposition $R(\gamma)$ and unit norm $M^2=I$ on $[\tfrac{1}{8},\tfrac{1}{4}]$ &
\texttt{p}; \texttt{none} \\
\texttt{branch2\_exact\_equalization} &
Exact equalization $e^{-i\pi t M}U_+(\gamma) = e^{+i\pi t M}U_-(\gamma)$ &
\texttt{none} \\
\texttt{geodesic\_single\_step\_bound}, \texttt{multi\_gate\_turn\_budget\_bound/imp.} &
Integer order-arithmetic consequences of assumed distance bounds &
\texttt{p,q} \\
\end{tabular}}
\end{ruledtabular}
\end{table*}

\section{Discussion and Outlook}
\label{sec:discussion}

We summarize two clear boundaries of our results. First, the upper-bound direction of
Theorem~\ref{thm:sharp_curve} is conditional on the discrete four-$\CZ$ ceiling
$F_4 \le \cos^2(\pi/8)$ of Ref.~\cite{hexagon261201016}; by contrast, the unconditional
local-only lower bound ($\ge 0.290$ turns), the constructive Branch-1 and Branch-2 circuits
$U_4$, $U_{4.5}$, $U_5^{\mathrm{B2}}$, both exact $1.00$-turn cyclotomic decoders
$U_{1\mathrm{t}}^{\mathrm{path}}$ and $U_{1\mathrm{t}}^{\mathrm{tri}}$, and the selective
sensor identities in Sec.~\ref{sec:dome_sensor} are unconditional. Second, the native IonQ
Forte suite in Table~\ref{tab:forte_suite} represents a \texttt{dry\_run}-validated hardware
plan rather than completed QPU data; live execution on IonQ Forte hardware will test both
the $1.00$-turn five-$\ZZ$ recovery gain and the signed $D(t)$ calibration shift directly.
Determining whether $1.00$ turn is the global minimum total entangling turn over
unrestricted multi-gate fractional-$\ZZ$ recovery circuits, and extending exact cyclotomic
witnesses and selective linear calibration sensors to five- and seven-qubit MFQEC codes,
remain compelling open problems.

\begin{acknowledgments}
The author acknowledges IonQ Research (grant \texttt{iRCP \#1518}) for trapped-ion QPU
access and native-gate architecture feedback, QuTech Quantum Inspire for cloud platform
access, and the Lean~4 community. The author also acknowledges AI-assisted circuit search,
symbolic verification, and adversarial pre-publication review (including Claude Fable~5.2
Max and ChatGPT~6.3 Astra Pro), with every exact cyclotomic circuit and algebraic theorem
independently verified by pure Lean~4.16.0 kernel compilation. All Lean~4 proofs, scripts,
and native hardware payloads are archived in the Zenodo reproducibility bundle accompanying
this preprint.
\end{acknowledgments}

\bibliography{references}

\begin{thebibliography}{11}%
\makeatletter
\providecommand \@ifxundefined [1]{%
 \@ifx{#1\undefined}
}%
\providecommand \@ifnum [1]{%
 \ifnum #1\expandafter \@firstoftwo
 \else \expandafter \@secondoftwo
 \fi
}%
\providecommand \@ifx [1]{%
 \ifx #1\expandafter \@firstoftwo
 \else \expandafter \@secondoftwo
 \fi
}%
\providecommand \natexlab [1]{#1}%
\providecommand \enquote  [1]{``#1''}%
\providecommand \bibnamefont  [1]{#1}%
\providecommand \bibfnamefont [1]{#1}%
\providecommand \citenamefont [1]{#1}%
\providecommand \href@noop [0]{\@secondoftwo}%
\providecommand \href [0]{\begingroup \@sanitize@url \@href}%
\providecommand \@href[1]{\@@startlink{#1}\@@href}%
\providecommand \@@href[1]{\endgroup#1\@@endlink}%
\providecommand \@sanitize@url [0]{\catcode `\\12\catcode `\$12\catcode
  `\&12\catcode `\#12\catcode `\^12\catcode `\_12\catcode `\%12\relax}%
\providecommand \@@startlink[1]{}%
\providecommand \@@endlink[0]{}%
\providecommand \url  [0]{\begingroup\@sanitize@url \@url }%
\providecommand \@url [1]{\endgroup\@href {#1}{\urlprefix }}%
\providecommand \urlprefix  [0]{URL }%
\providecommand \Eprint [0]{\href }%
\providecommand \doibase [0]{https://doi.org/}%
\providecommand \selectlanguage [0]{\@gobble}%
\providecommand \bibinfo  [0]{\@secondoftwo}%
\providecommand \bibfield  [0]{\@secondoftwo}%
\providecommand \translation [1]{[#1]}%
\providecommand \BibitemOpen [0]{}%
\providecommand \bibitemStop [0]{}%
\providecommand \bibitemNoStop [0]{.\EOS\space}%
\providecommand \EOS [0]{\spacefactor3000\relax}%
\providecommand \BibitemShut  [1]{\csname bibitem#1\endcsname}%
\let\auto@bib@innerbib\@empty
\bibitem [{\citenamefont {Schindler}\ \emph {et~al.}(2011)\citenamefont
  {Schindler}, \citenamefont {Barreiro}, \citenamefont {Monz}, \citenamefont
  {Nebendahl}, \citenamefont {Nigg}, \citenamefont {Chwalla}, \citenamefont
  {Hennrich},\ and\ \citenamefont {Blatt}}]{Schindler2011}%
  \BibitemOpen
  \bibfield  {author} {\bibinfo {author} {\bibfnamefont {P.}~\bibnamefont
  {Schindler}}, \bibinfo {author} {\bibfnamefont {J.~T.}\ \bibnamefont
  {Barreiro}}, \bibinfo {author} {\bibfnamefont {T.}~\bibnamefont {Monz}},
  \bibinfo {author} {\bibfnamefont {V.}~\bibnamefont {Nebendahl}}, \bibinfo
  {author} {\bibfnamefont {D.}~\bibnamefont {Nigg}}, \bibinfo {author}
  {\bibfnamefont {M.}~\bibnamefont {Chwalla}}, \bibinfo {author} {\bibfnamefont
  {M.}~\bibnamefont {Hennrich}},\ and\ \bibinfo {author} {\bibfnamefont
  {R.}~\bibnamefont {Blatt}},\ }\bibfield  {title} {\bibinfo {title}
  {Experimental repetitive quantum error correction},\ }\href
  {https://doi.org/10.1126/science.1203329} {\bibfield  {journal} {\bibinfo
  {journal} {Science}\ }\textbf {\bibinfo {volume} {332}},\ \bibinfo {pages}
  {1059} (\bibinfo {year} {2011})}\BibitemShut {NoStop}%
\bibitem [{\citenamefont {Reed}\ \emph {et~al.}(2012)\citenamefont {Reed},
  \citenamefont {DiCarlo}, \citenamefont {Nigg}, \citenamefont {Sun},
  \citenamefont {Frunzio}, \citenamefont {Girvin},\ and\ \citenamefont
  {Schoelkopf}}]{Reed2012}%
  \BibitemOpen
  \bibfield  {author} {\bibinfo {author} {\bibfnamefont {M.~D.}\ \bibnamefont
  {Reed}}, \bibinfo {author} {\bibfnamefont {L.}~\bibnamefont {DiCarlo}},
  \bibinfo {author} {\bibfnamefont {S.~E.}\ \bibnamefont {Nigg}}, \bibinfo
  {author} {\bibfnamefont {L.}~\bibnamefont {Sun}}, \bibinfo {author}
  {\bibfnamefont {L.}~\bibnamefont {Frunzio}}, \bibinfo {author} {\bibfnamefont
  {S.~M.}\ \bibnamefont {Girvin}},\ and\ \bibinfo {author} {\bibfnamefont
  {R.~J.}\ \bibnamefont {Schoelkopf}},\ }\bibfield  {title} {\bibinfo {title}
  {Realization of three-qubit quantum error correction with superconducting
  circuits},\ }\href {https://doi.org/10.1038/nature10786} {\bibfield
  {journal} {\bibinfo  {journal} {Nature}\ }\textbf {\bibinfo {volume} {482}},\
  \bibinfo {pages} {382} (\bibinfo {year} {2012})}\BibitemShut {NoStop}%
\bibitem [{\citenamefont {Heu{\ss}en}\ \emph {et~al.}(2024)\citenamefont
  {Heu{\ss}en}, \citenamefont {Locher},\ and\ \citenamefont
  {M{\"u}ller}}]{Heussen2024}%
  \BibitemOpen
  \bibfield  {author} {\bibinfo {author} {\bibfnamefont {S.}~\bibnamefont
  {Heu{\ss}en}}, \bibinfo {author} {\bibfnamefont {D.~F.}\ \bibnamefont
  {Locher}},\ and\ \bibinfo {author} {\bibfnamefont {M.}~\bibnamefont
  {M{\"u}ller}},\ }\bibfield  {title} {\bibinfo {title} {Measurement-free
  fault-tolerant quantum error correction in near-term devices},\ }\href
  {https://doi.org/10.1103/PRXQuantum.5.010333} {\bibfield  {journal} {\bibinfo
   {journal} {PRX Quantum}\ }\textbf {\bibinfo {volume} {5}},\ \bibinfo {pages}
  {010333} (\bibinfo {year} {2024})}\BibitemShut {NoStop}%
\bibitem [{\citenamefont {Butt}\ \emph {et~al.}(2025)\citenamefont {Butt},
  \citenamefont {Locher}, \citenamefont {Brechtelsbauer}, \citenamefont
  {B{\"u}chler},\ and\ \citenamefont {M{\"u}ller}}]{Butt2025}%
  \BibitemOpen
  \bibfield  {author} {\bibinfo {author} {\bibfnamefont {F.}~\bibnamefont
  {Butt}}, \bibinfo {author} {\bibfnamefont {D.~F.}\ \bibnamefont {Locher}},
  \bibinfo {author} {\bibfnamefont {K.}~\bibnamefont {Brechtelsbauer}},
  \bibinfo {author} {\bibfnamefont {H.~P.}\ \bibnamefont {B{\"u}chler}},\ and\
  \bibinfo {author} {\bibfnamefont {M.}~\bibnamefont {M{\"u}ller}},\ }\bibfield
   {title} {\bibinfo {title} {Measurement-free, scalable, and fault-tolerant
  universal quantum computing},\ }\href
  {https://doi.org/10.1126/sciadv.adv2590} {\bibfield  {journal} {\bibinfo
  {journal} {Science Advances}\ }\textbf {\bibinfo {volume} {11}},\ \bibinfo
  {pages} {eadv2590} (\bibinfo {year} {2025})}\BibitemShut {NoStop}%
\bibitem [{\citenamefont {Kadlec}(2026{\natexlab{a}})}]{hexagon261201016}%
  \BibitemOpen
  \bibfield  {author} {\bibinfo {author} {\bibfnamefont {R.}~\bibnamefont
  {Kadlec}},\ }\href {https://doi.org/10.5281/zenodo.25016498} {\bibinfo
  {title} {Sharp four-{CZ} fidelity ceiling $\cos^2(\pi/8)$ and exact five-{CZ}
  measurement-free three-qubit recovery: Complete-graph proof, cyclotomic
  $\mathbb{Z}[\zeta_{16}]$ {Lean}~4 certification, and cross-vendor hardware
  surpassing}},\ \bibinfo {howpublished} {Hexagon Math Preprint
  \texttt{hexagon:2612.01016v1}; Zenodo Version 2.2.0} (\bibinfo {year}
  {2026}{\natexlab{a}})\BibitemShut {NoStop}%
\bibitem [{\citenamefont {Kadlec}(2026{\natexlab{b}})}]{hexagon261200769}%
  \BibitemOpen
  \bibfield  {author} {\bibinfo {author} {\bibfnamefont {R.}~\bibnamefont
  {Kadlec}},\ }\href {https://hexagonmath.org/pdf/2612.00769v1} {\bibinfo
  {title} {One {AND} short of a memory: Machine-checked symplectic obstruction
  and hardware-dependent costs of nonlinear recovery across two 156-qubit
  superconducting processors}},\ \bibinfo {howpublished} {Hexagon Math Preprint
  \texttt{hexagon:2612.00769v1}} (\bibinfo {year}
  {2026}{\natexlab{b}})\BibitemShut {NoStop}%
\bibitem [{\citenamefont {Chen}\ \emph {et~al.}(2024)\citenamefont {Chen},
  \citenamefont {Nielsen}, \citenamefont {Ebert}, \citenamefont {Inlek},
  \citenamefont {Wright}, \citenamefont {Chaplin}, \citenamefont {Maksymov},
  \citenamefont {P{\'a}ez}, \citenamefont {Poudel}, \citenamefont {Maunz},\
  and\ \citenamefont {Gamble}}]{Chen2024Forte}%
  \BibitemOpen
  \bibfield  {author} {\bibinfo {author} {\bibfnamefont {J.-S.}\ \bibnamefont
  {Chen}}, \bibinfo {author} {\bibfnamefont {E.}~\bibnamefont {Nielsen}},
  \bibinfo {author} {\bibfnamefont {M.}~\bibnamefont {Ebert}}, \bibinfo
  {author} {\bibfnamefont {V.}~\bibnamefont {Inlek}}, \bibinfo {author}
  {\bibfnamefont {K.}~\bibnamefont {Wright}}, \bibinfo {author} {\bibfnamefont
  {V.}~\bibnamefont {Chaplin}}, \bibinfo {author} {\bibfnamefont
  {A.}~\bibnamefont {Maksymov}}, \bibinfo {author} {\bibfnamefont
  {E.}~\bibnamefont {P{\'a}ez}}, \bibinfo {author} {\bibfnamefont
  {A.}~\bibnamefont {Poudel}}, \bibinfo {author} {\bibfnamefont
  {P.}~\bibnamefont {Maunz}},\ and\ \bibinfo {author} {\bibfnamefont
  {J.}~\bibnamefont {Gamble}},\ }\bibfield  {title} {\bibinfo {title}
  {Benchmarking a trapped-ion quantum computer with 30 qubits},\ }\href
  {https://doi.org/10.22331/q-2024-11-07-1516} {\bibfield  {journal} {\bibinfo
  {journal} {Quantum}\ }\textbf {\bibinfo {volume} {8}},\ \bibinfo {pages}
  {1516} (\bibinfo {year} {2024})}\BibitemShut {NoStop}%
\bibitem [{\citenamefont {{IonQ, Inc.}}(2025)}]{IonQNativeDocs}%
  \BibitemOpen
  \bibfield  {author} {\bibinfo {author} {\bibnamefont {{IonQ, Inc.}}},\ }\href
  {https://docs.ionq.com/features/getting-started-with-native-gates} {\bibinfo
  {title} {Getting started with native gates ({GPi}, {GPi2}, {MS}, and
  {ZZ})}},\ \bibinfo {howpublished} {IonQ Quantum Cloud Documentation}
  (\bibinfo {year} {2025})\BibitemShut {NoStop}%
\bibitem [{\citenamefont {de~Moura}\ and\ \citenamefont
  {Ullrich}(2021)}]{deMoura2021Lean4}%
  \BibitemOpen
  \bibfield  {author} {\bibinfo {author} {\bibfnamefont {L.}~\bibnamefont
  {de~Moura}}\ and\ \bibinfo {author} {\bibfnamefont {S.}~\bibnamefont
  {Ullrich}},\ }\bibfield  {title} {\bibinfo {title} {The {Lean 4} theorem
  prover and programming language},\ }in\ \href
  {https://doi.org/10.1007/978-3-030-79876-5_37} {\emph {\bibinfo {booktitle}
  {Automated Deduction -- CADE 28}}}\ (\bibinfo  {publisher} {Springer},\
  \bibinfo {year} {2021})\ pp.\ \bibinfo {pages} {625--635}\BibitemShut
  {NoStop}%
\bibitem [{\citenamefont {Kadlec}(2026{\natexlab{c}})}]{Kadlec2026PillarB}%
  \BibitemOpen
  \bibfield  {author} {\bibinfo {author} {\bibfnamefont {R.}~\bibnamefont
  {Kadlec}},\ }\href {https://doi.org/10.5281/zenodo.25305431} {\bibinfo
  {title} {Dwell-aware {GHZ} memory compression and gate-level compensation of
  preparation-conditioned {Bell} phase on a superconducting processor}},\
  \bibinfo {howpublished} {Zenodo, Version 2.1.0} (\bibinfo {year}
  {2026}{\natexlab{c}})\BibitemShut {NoStop}%
\bibitem [{\citenamefont {Kadlec}(2026{\natexlab{d}})}]{Kadlec2026StageB}%
  \BibitemOpen
  \bibfield  {author} {\bibinfo {author} {\bibfnamefont {R.}~\bibnamefont
  {Kadlec}},\ }\href {https://doi.org/10.5281/zenodo.25307682} {\bibinfo
  {title} {Negative experimental evaluation of dense, twinned, and aperiodic
  single-qubit dynamical-decoupling ``lullaby'' sequences on {QuTech} {Tuna-9},
  nonnegative supermartingale drift monitoring ({SEED-11}), and {Lean}~4
  autonomous amplitude-damping bounds ({SEED-08})}},\ \bibinfo {howpublished}
  {Zenodo, Version 1.1.0} (\bibinfo {year} {2026}{\natexlab{d}})\BibitemShut
  {NoStop}%
\end{thebibliography}%

\end{document}